\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!70!black]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Fb}{\overline{\mathbb{F}}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\PsAut}{\mathrm{PsAut}}
\newcommand{\Fix}{\mathrm{Fix}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\gbinom}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}

\title[Random alternating matrix spaces are rigid from dimension three]{Random alternating matrix spaces are rigid exactly from dimension three}
\author{David Ganz}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $\Lambda(n,q)$ be the space of $n\times n$ alternating matrices over $\F_q$, of dimension $N=\binom n2$, and let $\GL_n(q)$ act on its subspaces by congruence. We prove that for every prime power $q$, every $n\ge 400$ and every $m$ with $3\le m\le N-3$, a uniformly random $m$-dimensional subspace of $\Lambda(n,q)$ has automorphism group consisting of the scalar matrices only, with probability at least $1-3q^{-n/40}$. For $m\in\{1,2,N-2,N-1\}$ no subspace has this property. Consequently the number of congruence classes of $m$-dimensional subspaces is $(1+\eta)\gbinom Nm/|\PGL_n(q)|$ with $0\le\eta\le 3q^{-n/40}$ exactly in the range $3\le m\le N-3$, a linear-algebraic analogue of Wright's theorem on unlabelled graphs with a sharp threshold. Bl\"aser, Li, Qiao and Rogovskyy proved the enumeration for $m=\lceil Cn+R\rceil$ and asked for the restriction $m=\Theta(n)$ to be relaxed; Li and Qiao had obtained automorphism groups of order $q^{O(n)}$ for $m=cn$. As a consequence, for every odd prime $p$ and every $3\le m\le N-3$, almost every $p$-group of class two and exponent $p$ with $|G/G'|=p^n$ and $|G'|=p^m$ satisfies $|\Aut(G)|=(p-1)p^{nm}$, both for a random presentation and for a random isomorphism class. The proof rests on three bounds valid in every characteristic: a bound for the fixed space of the exterior square of a unipotent map, a bound for the eigenspaces of $\Lambda^2R$ in terms of the dimension of the conjugacy class of $R$, and a rearrangement bound for the fixed space of $\Lambda^2R\otimes T$. These are combined with a count of conjugacy classes of $\GL_n(q)$ stratified by the number of invariant factors.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}

\subsection{Background}
Erd\H{o}s and R\'enyi \cite{ErdosRenyi} showed that almost every graph is asymmetric. Wright \cite{Wright} determined exactly when the analogous statement holds for graphs with a prescribed number $e$ of edges: the number of unlabelled graphs on $n$ vertices with $e$ edges is asymptotic to $\binom{\binom n2}{e}/n!$ if and only if $\min\bigl(e,\binom n2-e\bigr)/n-\tfrac12\log n\to\infty$. This is also the range in which the random graph with $e$ edges is asymmetric with high probability.

Li and Qiao \cite{LiQiao} introduced a linear-algebraic analogue of this picture. A graph on $n$ vertices is replaced by a subspace $S$ of the space $\Lambda(n,q)$ of alternating $n\times n$ matrices over $\F_q$; the symmetric group is replaced by $\GL_n(q)$, acting by congruence $A\mapsto P^{\mathsf T}AP$; and the number of edges is replaced by $m=\dim S$. Put
\[
\Aut(S)=\{P\in\GL_n(q):P^{\mathsf T}SP=S\}.
\]
This group always contains the scalar matrices $\F_q^\times I$, and $S$ is called \emph{rigid} if $\Aut(S)=\F_q^\times I$. The motivation is twofold. Through Baer's correspondence, subspaces of dimension $m$ of $\Lambda(n,p)$ up to congruence are the same as $p$-groups of class two and exponent $p$ with $|G/G'|=p^n$ and $|G'|=p^m$, for $p$ odd \cite{Baer}, so rigidity and enumeration of matrix spaces translate into statements about automorphism groups and the number of such groups \cite{Higman,BNV}. And the isomorphism problem for alternating matrix spaces is a central case of the group and tensor isomorphism problems; random instances are the natural average case \cite{LiQiao,BLQW}.

Li and Qiao \cite[Corollary~2]{LiQiao} proved that for $m=cn$ with $c$ constant, all but a $q^{-\Omega(n)}$ fraction of $m$-dimensional subspaces have $|\Aut(S)|=q^{O(n)}$. Brooksbank, Li, Qiao and Wilson \cite{BLQW} showed that for $\Omega(1)\le m\le N-O(1)$ the order is $q^{O(n+m)}$ for all but a $q^{-\Omega(n^2)}$ fraction. Bl\"aser, Li, Qiao and Rogovskyy \cite{BLQR} proved the Wright-type enumeration
\[
g(n,m)\sim\gbinom Nm\Big/|\PGL_n(q)|\qquad(n\to\infty)
\]
for $m=\lceil Cn+R\rceil$, where $g(n,m)$ is the number of congruence classes of $m$-dimensional subspaces, and remarked after their Theorem~1.5 that, compared with Wright's theorem, the range $m=\Theta(n)$ is restrictive and that it is an interesting open problem to relax it. They also expressed the expectation that a random matrix space has trivial automorphism group as long as $n$, $m$ and $q$ are reasonably large.

\subsection{Main results}
We remove the restriction completely and find the sharp threshold. Throughout, $N=\binom n2$.

\begin{maintheorem}[Rigidity and its threshold]\label{thm:A}
Let $q$ be a prime power and $n\ge 400$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $3\le m\le N-3$, a uniformly random $S\in\Gr(m,\Lambda(n,q))$ satisfies $\Aut(S)=\F_q^\times I$ with probability at least $1-3q^{-n/40}$.
\item If $m\in\{1,2,N-2,N-1\}$, every $S\in\Gr(m,\Lambda(n,q))$ satisfies $|\Aut(S)|\ge q^{n+4}/16>q-1$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Enumeration]\label{thm:B}
Let $n\ge400$. If $3\le m\le N-3$, then
\[
g(n,m)=(1+\eta)\,\frac{\gbinom Nm}{|\PGL_n(q)|},\qquad 0\le\eta\le 3q^{-n/40}.
\]
If $m\in\{1,2,N-2,N-1\}$, then $g(n,m)\ge \dfrac{q^{n+3}}{16}\cdot\dfrac{\gbinom Nm}{|\PGL_n(q)|}$.
\end{maintheorem}

Thus the Wright-type asymptotic holds for fixed $q$ and $n\to\infty$, uniformly in $m$, exactly on the range $3\le m\le N-3$. Unlike Wright's threshold for graphs, the threshold here does not grow with $n$.

\begin{maintheorem}[Groups of class two and exponent $p$]\label{thm:C}
Let $p$ be an odd prime, $n\ge 400$ and $3\le m\le N-3$. Let $G$ be either the group attached to a uniformly random $S\in\Gr(m,\Lambda(n,p))$, or a uniformly random isomorphism class of $p$-groups of class two and exponent $p$ with $|G/G'|=p^n$ and $|G'|=p^m$. Then
\[
|\Aut(G)|=(p-1)\,p^{nm}
\]
with probability $1-O(p^{-n/40})$.
\end{maintheorem}

The order $(p-1)p^{nm}$ is the least possible: every such group has the $p^{nm}$ central automorphisms $x\mapsto x\,\varphi(xG')$ with $\varphi\in\Hom(G/G',G')$, and the $p-1$ automorphisms induced by the scalars. For $m=\Theta(n)$, which contains Higman's dominant regime $m\approx n/2$ \cite{Higman}, Theorem~\ref{thm:C} is consistent with the enumeration of \cite{BLQR}; the new content is the full range.

\subsection{Method}
We work in the tuple model. Put $V=\F_q^n$, $W=\F_q^m$ and $\Omega=\Lambda^2V\otimes W$, the space of $m$-tuples of alternating matrices, with the action of $G=\GL(V)\times\GL(W)$. For $A\in\Omega$ let $\PsAut(A)$ be its stabiliser. It always contains the group $Z=\{(aI,bI):a^2b=1\}$ of order $q-1$. The core result is the tuple version of Theorem~\ref{thm:A}.

\begin{theorem}[Tuple model]\label{thm:tuple}
Let $n\ge 400$ and $3\le m\le N/2$, and let $A\in\Omega$ be uniform. Then
\[
\Pr[\PsAut(A)\ne Z]\le 3q^{-n/40},\qquad \mathbb E\bigl[[\PsAut(A):Z]-1\,\big|\,A\text{ injective}\bigr]\le 3q^{-n/40}.
\]
\end{theorem}

The proof is a first-moment argument over the group:
\[
\Pr[\PsAut(A)\ne Z]\le \Pr[A\text{ not injective}]+\sum_{g\notin Z}\Pr[gA=A,\ A\text{ injective}],
\]
with $\Pr[gA=A]=q^{-\codim\Fix(g)}$. Grouping $g=(R,T)$ by conjugacy classes, the class of $R$ has about $q^{D(R)}$ elements, where $D(R)$ is the dimension of its conjugacy class, and similarly for $T$. Everything therefore reduces to proving that $\codim\Fix(\Lambda^2R\otimes T)$ exceeds $D(R)+D(T)$ by a margin that beats the number of conjugacy classes. This is achieved by three bounds, valid over every field:
\begin{itemize}
\item Lemma~\ref{lem:unip}: for unipotent $u$ on $\Fb^N$ with $s$ Jordan blocks and centraliser dimension $c$, $\dim\Fix(\Lambda^2u)\le (c+N)/2-s$;
\item Lemma~\ref{lem:eig}: every eigenspace of $\Lambda^2R$ has codimension at least $D(R)(\tfrac12-\tfrac4n)$ in $\Lambda^2V$;
\item Lemma~\ref{lem:fix}: a rearrangement bound for $\codim\Fix(\Lambda^2R\otimes T)$ in terms of the eigenspace defect of $\Lambda^2R$ and the number of invariant factors of $T$.
\end{itemize}
The factor $\tfrac12$ in Lemma~\ref{lem:eig} is the crux. With $m\ge3$ copies it gives $\codim\ge 3\cdot\tfrac12 D(R)>D(R)$, which pays for the conjugacy class of $R$. With $m=2$ one gets only $D(R)$, with no margin, and indeed the theorem fails there. Lemma~\ref{lem:count} supplies the class count, stratified by the number $\rho(R)=n-s(R)$, where $s(R)$ is the number of invariant factors.

Duality $S\mapsto S^\perp$ transfers the result from $m\le N/2$ to $m\ge N/2$. Burnside's lemma turns the expectation bound into Theorem~\ref{thm:B}, and Baer's correspondence turns it into Theorem~\ref{thm:C}.

\subsection{Organisation}
Section~\ref{sec:prelim} fixes notation. Sections~\ref{sec:unip}--\ref{sec:count} prove the four lemmas. Section~\ref{sec:tuple} proves Theorem~\ref{thm:tuple}. Section~\ref{sec:spaces} proves Theorems~\ref{thm:A} and~\ref{thm:B}. Section~\ref{sec:groups} proves Theorem~\ref{thm:C}. Section~\ref{sec:open} collects remarks and open problems. No step of any proof depends on computer calculation.

\section{Notation and preliminaries}\label{sec:prelim}

Let $\F=\F_q$ and let $\Fb$ be an algebraic closure. Every kernel and fixed-space dimension below is the dimension of the kernel of a matrix with entries in $\F$, hence is the same over $\F$ and over $\Fb$. We therefore compute over $\Fb$ whenever convenient.

\subsection{Jordan data}
For $R\in\GL_n(\Fb)$ and an eigenvalue $\lambda$, let $\pi_\lambda$ be the partition formed by the sizes of the Jordan blocks of $R$ at $\lambda$. Let $\pi^*_\lambda$ be the conjugate partition, so that $\pi^*_{\lambda,k}$ is the number of blocks of size at least $k$. Put $n_\lambda=|\pi_\lambda|$ and $s_\lambda=\pi^*_{\lambda,1}=\dim\ker(R-\lambda)$. Define
\begin{align*}
c(R)&=\sum_\lambda\sum_k(\pi^*_{\lambda,k})^2 &&\text{(dimension of the centraliser of $R$)},\\
D(R)&=n^2-c(R)&&\text{(dimension of the conjugacy class)},\\
s(R)&=\max_\lambda s_\lambda&&\text{(the number of invariant factors of $R$)},\\
\rho(R)&=n-s(R).
\end{align*}
Then $\rho(R)=0$ if and only if $R$ is scalar. The number $s(R)$ is also the least number of generators of $V$ as an $\F[x]$-module via $R$, and it is the same over $\F$ as over $\Fb$.

\begin{lemma}[Homomorphisms of torsion modules]\label{lem:hom}
Let $M,M'$ be finite-dimensional $\Fb[x]$-modules on which $x$ acts invertibly, with conjugate partitions $\pi^*_{\lambda}$ and $\pi'^*_{\lambda}$ at each eigenvalue $\lambda$. Then $\dim\Hom_{\Fb[x]}(M,M')=\sum_\lambda\sum_k\pi^*_{\lambda,k}\pi'^*_{\lambda,k}$.
\end{lemma}

\begin{proof}
Hom splits over generalised eigenspaces. On one eigenvalue,
\[\dim\Hom\bigl(\Fb[x]/(x-\lambda)^a,\ \Fb[x]/(x-\lambda)^b\bigr)=\min(a,b).\] Moreover $\sum_{i,j}\min(a_i,b_j)=\sum_k\#\{i:a_i\ge k\}\cdot\#\{j:b_j\ge k\}$, because $\min(a,b)$ counts the $k\ge1$ with $k\le a$ and $k\le b$.
\end{proof}

\begin{lemma}[Fixed spaces of tensor products]\label{lem:tensorfix}
Let $X\in\GL(U)$ and $Y\in\GL(W)$ be invertible linear maps of finite-dimensional $\Fb$-spaces. Then $\Fix(X\otimes Y)\subseteq U\otimes W$ is isomorphic to $\Hom_{\Fb[x]}\bigl((W^*,Y^{-\mathsf T}),(U,X)\bigr)$. In particular
\[
\dim\Fix(X\otimes Y)=\sum_{\mu}\sum_k\pi^*_{\mu,k}(X)\,\pi^*_{\mu^{-1},k}(Y).
\]
\end{lemma}

\begin{proof}
Identify $U\otimes W$ with $\Hom(W^*,U)$. Then $X\otimes Y$ acts by $\varphi\mapsto X\varphi Y^{\mathsf T}$, so $\varphi$ is fixed if and only if $X\varphi=\varphi Y^{-\mathsf T}$. The map $Y^{-\mathsf T}$ has eigenvalue $\mu$ with the same block sizes as $Y$ at $\mu^{-1}$, and Lemma~\ref{lem:hom} applies.
\end{proof}

\subsection{The tuple model}
Let $V=\F^n$, $W=\F^m$, $U=\Lambda^2V$ and $U_0=\dim U=N$. Put $\Omega=U\otimes W$, with $G=\GL(V)\times\GL(W)$ acting by $(R,T)\cdot(\omega\otimes w)=(\Lambda^2R\,\omega)\otimes Tw$. Identifying $\Lambda^2V$ with $\Lambda(n,q)$, $\Lambda^2R$ is $M\mapsto RMR^{\mathsf T}$, and an element $A\in\Omega$ is an $m$-tuple $(A_1,\dots,A_m)$ of alternating matrices, or equivalently a linear map $\hat A:W^*\to U$. We call $A$ \emph{injective} if $\hat A$ is, that is, if $A_1,\dots,A_m$ are linearly independent. For $A\in\Omega$ we put $\PsAut(A)=\mathrm{Stab}_G(A)$ and $Z=\{(aI,bI):a\in\F^\times,\ b=a^{-2}\}$. Then $Z$ has order $q-1$ and lies in every $\PsAut(A)$.

Since $\Fix(g)\subseteq\Omega$ is an $\F$-subspace, for uniform $A$ we have
\begin{equation}\label{eq:prfix}
\Pr[gA=A]=q^{-\codim_\Omega\Fix(g)}.
\end{equation}

\section{The exterior square of a unipotent map}\label{sec:unip}

\begin{lemma}\label{lem:unip}
Let $u$ be a unipotent endomorphism of $Y=K^N$ over a field $K$, with Jordan partition $\pi=(\pi_1,\dots,\pi_s)$, so $s=s(u)$. Let $c=\sum_{i,j}\min(\pi_i,\pi_j)=c(u)$. Then
\[
\dim\Fix(\Lambda^2u)\le\frac{c+N}{2}-s.
\]
\end{lemma}

\begin{proof}
Identify $\Lambda^2Y$ with the space of alternating bilinear forms on $Y^*$, so that $\Lambda^2u$ acts by $\omega\mapsto\omega(u^{\mathsf T}\cdot,u^{\mathsf T}\cdot)$. Put $v=u^{\mathsf T}$, which is unipotent with the same partition, and $y=v-1$. Then $\Fix(\Lambda^2u)$ is the space of alternating forms $\omega$ on $Y^*$ with $\omega(vx,vz)=\omega(x,z)$ for all $x,z$.

For such $\omega$ we have $\omega(x,vz)=\omega(v^{-1}x,z)$, hence $\omega(x,yz)=\omega(y'x,z)$ with $y'=v^{-1}-1=-y(1+y)^{-1}$. The same identity holds with the arguments swapped. Choose $e_1,\dots,e_s$ with $Y^*=\bigoplus_i K[y]e_i$ and $y^{\pi_i}e_i=0$. Moving powers of $y$ from the first argument to the second, every value $\omega(y^ae_i,y^be_j)$ is a linear combination of the numbers
\[
z_{ij}(b):=\omega(e_i,y^be_j),\qquad 0\le b<\pi_j .
\]
So $\omega$ is determined by these numbers. Moreover $z_{ij}(b)=\omega(y'^be_i,e_j)$, and $y'^b=(-1)^by^b(1+y)^{-b}$ kills $e_i$ when $b\ge\pi_i$. Hence $z_{ij}(b)=0$ unless $b<\min(\pi_i,\pi_j)$.

Antisymmetry gives
\[
z_{ij}(b)=-\omega(y^be_j,e_i)=-\omega(e_j,y'^be_i)=-(-1)^b\Bigl[z_{ji}(b)+\sum_{c>b}\kappa_{bc}\,z_{ji}(c)\Bigr]
\]
for constants $\kappa_{bc}\in K$ coming from the expansion $(1+y)^{-b}=1+\sum_{c\ge1}\kappa'_{c}y^c$. Thus for $i\ne j$ the vector $(z_{ij}(b))_b$ is determined by $(z_{ji}(c))_c$, by a triangular system. For $i=j$ we also have $z_{ii}(0)=\omega(e_i,e_i)=0$.

Therefore the linear map
\[
\omega\longmapsto\Bigl((z_{ij}(b))_{i<j,\ b<\min(\pi_i,\pi_j)},\ (z_{ii}(b))_{1\le b<\pi_i}\Bigr)
\]
is injective on $\Fix(\Lambda^2u)$. Its target has dimension
\[
\sum_{i<j}\min(\pi_i,\pi_j)+\sum_i(\pi_i-1)=\frac{c-N}2+N-s=\frac{c+N}2-s.\qedhere
\]
\end{proof}

\begin{remark}
For $u=1$ we have $c=N^2$, $s=N$, and the bound is $\binom N2$, which is attained. The bound holds in characteristic two, where the diagonal coordinates $z_{ii}(b)$ are not determined by antisymmetry; the proof simply keeps them all as free coordinates.
\end{remark}

\section{Eigenspaces of $\Lambda^2R$}\label{sec:eig}

For $R\in\GL_n(\Fb)$ and $\mu\in\Fb^\times$, let $K(\mu)=\dim\ker(\Lambda^2R-\mu)$, and let
\[
\delta(R)=U_0-\max_{\mu}K(\mu)
\]
be the codimension of the largest eigenspace of $\Lambda^2R$ on $\Lambda^2V$.

\begin{lemma}\label{lem:eig}
Let $R\in\GL_n(\Fb)$ and $\mu\in\Fb^\times$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K(\mu)\le(c(R)+n)/2$, that is, $U_0-K(\mu)\ge D(R)/2-n$.
\item If $n\ge16$ and $\rho(R)\le n/4$, then $U_0-K(\mu)\ge D(R)/2-\rho(R)$.
\item If $n\ge 16$, then $D(R)\ge n\rho(R)$ and $\delta(R)\ge D(R)\bigl(\tfrac12-\tfrac4n\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $V=\bigoplus_\lambda V_\lambda$ be the decomposition into generalised eigenspaces, with $R|_{V_\lambda}=\lambda u_\lambda$ and $u_\lambda$ unipotent. Then
\[
\Lambda^2V=\bigoplus_\lambda\Lambda^2V_\lambda\ \oplus\bigoplus_{\{\lambda,\lambda'\},\,\lambda\ne\lambda'}V_\lambda\wedge V_{\lambda'}.
\]
On $V_\lambda\wedge V_{\lambda'}\cong V_\lambda\otimes V_{\lambda'}$ the map $\Lambda^2R$ is $\lambda\lambda'(u_\lambda\otimes u_{\lambda'})$, and on $\Lambda^2V_\lambda$ it is $\lambda^2\Lambda^2u_\lambda$. Hence, by Lemma~\ref{lem:tensorfix} applied to the unipotent parts,
\[
K(\mu)=\sum_{\substack{\{\lambda,\lambda'\}:\ \lambda\ne\lambda'\\ \lambda\lambda'=\mu}}\ \sum_k\pi^*_{\lambda,k}\pi^*_{\lambda',k}\ +\sum_{\lambda:\ \lambda^2=\mu}\dim\Fix(\Lambda^2u_\lambda).
\]
Call the eigenvalues in the first sum \emph{paired}, those in the second \emph{self}, and the rest \emph{uninvolved}. Each eigenvalue is of exactly one kind, since $\lambda$ can pair only with $\mu/\lambda$, and this equals $\lambda$ exactly for self eigenvalues. Write $c_\lambda=\sum_k(\pi^*_{\lambda,k})^2$, so that $c(R)=\sum_\lambda c_\lambda$. For a paired class,
\[
\sum_k\pi^*_{\lambda,k}\pi^*_{\lambda',k}=\frac{c_\lambda+c_{\lambda'}}2-\frac12\sum_k(\pi^*_{\lambda,k}-\pi^*_{\lambda',k})^2,
\]
and we call the last sum (with its factor $\frac12$) the \emph{slack} of the pair. By Lemma~\ref{lem:unip}, the self terms are at most $(c_\lambda+n_\lambda)/2-s_\lambda$. Summing,
\begin{equation}\label{eq:star}
K(\mu)\le\frac{c(R)}2+\sum_{\text{self}}\Bigl(\frac{n_\lambda}2-s_\lambda\Bigr)-\sum_{\text{pairs}}\text{slack}-\frac12\sum_{\text{uninvolved}}c_\lambda .
\end{equation}

(a) Drop the last two terms, use $s_\lambda\ge0$ and $\sum n_\lambda\le n$. This gives $K(\mu)\le(c(R)+n)/2$, and $U_0-K(\mu)\ge\frac{n^2-n}2-\frac{c+n}2=\frac D2-n$.

(b) Let $\lambda_0$ satisfy $s_{\lambda_0}=s(R)=s=n-\rho$. Then $n_{\lambda_0}\ge s\ge 3n/4$, and every other eigenvalue has $n_\lambda\le n-n_{\lambda_0}\le\rho$.
\begin{itemize}
\item If $\lambda_0$ is self, then $\sum_{\text{self}}(n_\lambda/2-s_\lambda)\le n_{\lambda_0}/2-s+(n-n_{\lambda_0})/2=n/2-s$. Hence $K\le c/2+n/2-s$ and $U_0-K\ge\frac{n^2-c}2-n+s=\frac D2-\rho$.
\item If $\lambda_0$ is paired with $\lambda_0'$, then $s_{\lambda_0'}\le n_{\lambda_0'}\le\rho$, and the slack of this pair is at least $(s-s_{\lambda_0'})^2/2\ge(n-2\rho)^2/2\ge n^2/8$. The self sum is at most $\rho/2\le n/8$. So $K\le c/2+n/8-n^2/8\le c/2-n/2$ for $n\ge 8$, and $U_0-K\ge D/2$.
\item If $\lambda_0$ is uninvolved, the last term of \eqref{eq:star} is at least $c_{\lambda_0}/2\ge s^2/2\ge 9n^2/32$, while the self sum is at most $\rho/2\le n/8$. So again $K\le c/2-n/2$ and $U_0-K\ge D/2$.
\end{itemize}

(c) Since $\pi^*_{\lambda,k}\le s_\lambda\le s$, we get $c(R)\le\sum_\lambda\sum_k\pi^*_{\lambda,k}\,s=sn$, hence $D(R)\ge n^2-sn=n\rho$. If $\rho\le n/4$, then (b) gives $\delta\ge D/2-\rho\ge D/2-D/n$. If $\rho>n/4$, then $D\ge n\rho>n^2/4$, so $n<4D/n$, and (a) gives $\delta\ge D/2-n\ge D/2-4D/n$. In both cases $\delta\ge D(\tfrac12-\tfrac4n)$.
\end{proof}

\begin{remark}
The constant $\tfrac12$ is optimal. For $R=\mathrm{diag}(a,1,\dots,1)$ with $a\ne\pm1$, we have $D(R)=2(n-1)$ and the eigenspace of $\Lambda^2R$ for the eigenvalue $1$ has codimension $n-1=D(R)/2$. This is the source of the threshold $m=3$: a single slice gives codimension about $D(R)/2$, so three slices are needed to exceed $D(R)$.
\end{remark}

\section{Fixed spaces of $\Lambda^2R\otimes T$}\label{sec:fix}

\begin{lemma}\label{lem:fix}
Let $g=(R,T)\in G$, $\delta=\delta(R)$ and $\tau=m-s(T)$. Then
\[
\codim_\Omega\Fix(g)\ge\max(m\delta,\ \tau U_0).
\]
If moreover $\tau\le m/2$, then $\codim_\Omega\Fix(g)\ge\tau U_0+(m-2\tau)\delta$.
\end{lemma}

\begin{proof}
Put $X=\Lambda^2R$. By Lemma~\ref{lem:tensorfix}, $\dim\Fix(X\otimes T)=\sum_\iota a_\iota b_\iota$, where $\iota=(\mu,k)$ runs over pairs, $a_\iota=\pi^*_{\mu,k}(X)$ and $b_\iota=\pi^*_{\mu^{-1},k}(T)$. The $a_\iota$ are nonnegative with $\sum a_\iota=U_0$ and $\max a_\iota=\max_\mu\dim\ker(X-\mu)=U_0-\delta$. The $b_\iota$ are nonnegative with $\sum b_\iota=m$ and $\max b_\iota=s(T)=m-\tau$.

Hence $\dim\Fix\le(U_0-\delta)m$ and $\dim\Fix\le s(T)U_0$, which give the first two bounds. For the third, let $b_{\iota_0}=s(T)$ be a largest $b$. The other $b$'s sum to $\tau$, and the other $a$'s are at most $U_0-a_{\iota_0}$. So
\[
\dim\Fix\le a_{\iota_0}s(T)+\tau(U_0-a_{\iota_0}).
\]
When $s(T)\ge\tau$ the right-hand side is nondecreasing in $a_{\iota_0}$, and $a_{\iota_0}\le U_0-\delta$. Thus $\dim\Fix\le(U_0-\delta)(m-\tau)+\delta\tau$. Subtracting from $mU_0$ gives $\codim\ge\tau U_0+(m-2\tau)\delta$.
\end{proof}

\section{Counting conjugacy classes by the number of invariant factors}\label{sec:count}

\begin{lemma}\label{lem:count}
Let $n\ge1$ and $0\le\rho<n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\GL_n(q)$ has at most $q^{1+4\rho}$ conjugacy classes of elements $R$ with $\rho(R)=\rho$.
\item Each such class has at most $q^{D(R)+2+4\rho}$ elements.
\item For every $R$, $D(R)\le\rho(2n-\rho)\le 2n\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
(iii) We have $c(R)\ge c_{\lambda_0}\ge s_{\lambda_0}^2=s^2$, so $D\le n^2-s^2=(n-s)(n+s)=\rho(2n-\rho)$.

(i) Conjugacy classes of $\GL_n(q)$ correspond to chains of invariant factors $d_1\mid d_2\mid\dots\mid d_s$ of monic polynomials over $\F_q$ with nonzero constant term and $\sum\deg d_i=n$, where $s=s(R)=n-\rho$.

First suppose $\deg d_1=1$, say $d_1=x-\lambda$ with $\lambda\in\F_q^\times$. Then $x-\lambda$ divides every $d_i$. Write $d_i=(x-\lambda)e_i$; the $e_i$ form a chain with $\sum\deg e_i=n-s=\rho$. Let $e_{s-t+1},\dots,e_s$ be its nonconstant members, and put $g_1=e_{s-t+1}$ and $g_j=e_{s-t+j}/e_{s-t+j-1}$ for $2\le j\le t$. Then the chain is determined by the monic polynomials $g_1,\dots,g_t$, and $\sum_j(t-j+1)\deg g_j=\rho$. For each admissible degree vector $(\deg g_j)_j$ there are at most $q^{\sum_j\deg g_j}\le q^\rho$ choices of the $g_j$. The degree vectors correspond injectively to partitions of $\rho$ (part size $t-j+1$ with multiplicity $\deg g_j$), and there are at most $2^{\rho}$ of those. With $q-1$ choices of $\lambda$, there are at most $q\cdot2^\rho q^\rho\le q^{1+2\rho}$ classes.

Otherwise every $\deg d_i\ge2$, so $2s\le n$ and $n\le 2\rho$. The same argument applied to the whole chain bounds the number of chains of total degree $n$ by $2^nq^n\le(2q)^{2\rho}\le q^{4\rho}$.

(ii) The centraliser of $R$ is the unit group of $\mathcal A=\End_{\F[x]}(V_R)$, where $\dim_{\F}\mathcal A=c(R)$. By the structure of this algebra \cite[Ch.~IV, \S2]{Macdonald}, $\mathcal A/\operatorname{rad}\mathcal A\cong\prod_{(P,j)}M_{r_{P,j}}(\F_{q^{\deg P}})$. The product runs over irreducible $P$ and block sizes $j$ with multiplicity $r_{P,j}>0$. Since $|\GL_r(Q)|\ge Q^{r^2}\prod_{i\ge1}(1-2^{-i})\ge Q^{r^2}/4$, we get $|\mathcal A^\times|\ge q^{c(R)}4^{-f}$, where $f$ is the number of pairs $(P,j)$.
\begin{itemize}
\item In the first case of (i), $x-\lambda$ divides every invariant factor, so $R$ has exactly $s_\lambda=s$ Jordan blocks at $\lambda$. The pairs with $P=x-\lambda$ number at most $1+(n_\lambda-s)$, which bounds the number of distinct part sizes of a partition of $n_\lambda$ into $s$ parts. The other pairs number at most $n-n_\lambda$. So $f\le1+\rho$.
\item In the second case $f\le n\le2\rho$.
\end{itemize}
Hence $|\text{class}|=|\GL_n(q)|/|\mathcal A^\times|\le q^{n^2}4^{1+2\rho}q^{-c(R)}\le q^{D(R)+2+4\rho}$.
\end{proof}

\section{Rigidity in the tuple model}\label{sec:tuple}

\begin{proof}[Proof of Theorem~\ref{thm:tuple}]
Fix $n\ge400$ and $3\le m\le U_0/2$.

\emph{Step 1: non-injective tuples.} A tuple is not injective if $\hat A(w)=0$ for some nonzero $w\in W^*$. There are $(q^m-1)/(q-1)$ lines to consider, each with probability $q^{-U_0}$, so
\[
\Pr[A\text{ not injective}]\le\frac{q^m-1}{q-1}\,q^{-U_0}\le 2q^{m-U_0}\le 2q^{-U_0/2}\le q^{-n/40}.
\]

\emph{Step 2: scalar $R$ contributes nothing.} Let $R=aI$, let $A$ be injective, and suppose $gA=A$. Then $a^2\hat A\,T^{\mathsf T}=\hat A$, so $T=a^{-2}I$ and $g\in Z$. Hence only $g=(R,T)$ with $\rho(R)\ge1$ contribute to
\[
\Pr[\PsAut(A)\ne Z,\ A\text{ injective}]\le\sum_{g\notin Z,\ \rho(R)\ge1}\Pr[gA=A].
\]

\emph{Step 3: the required excess.} For $g=(R,T)$ write $D_R=D(R)$, $D_T=D(T)$, $\rho=\rho(R)$, $\tau=\tau(T)=m-s(T)$, $\delta=\delta(R)$ and
\[
E(g)=\codim\Fix(g)-D_R-D_T.
\]
The codimension depends only on the conjugacy classes of $R$ and $T$. By Lemma~\ref{lem:count}, applied to $\GL_n(q)$ and to $\GL_m(q)$, together with \eqref{eq:prfix}, the total contribution of all $g$ with given $(\rho,\tau)$ is at most
\[
q^{1+4\rho}\,q^{1+4\tau}\,q^{4+4\rho+4\tau}\max q^{-E(g)}=q^{6+8\rho+8\tau-\min E}.
\]
So it suffices to show that
\begin{equation}\label{eq:excess}
E(g)\ge9\rho+9\tau+6+n/40\qquad\text{for all $g$ with $\rho\ge1$.}
\end{equation}
Then the sum is at most $\sum_{\rho\ge1,\tau\ge0}q^{-\rho-\tau-n/40}\le 2q^{-n/40}$.

\emph{Step 4: proof of \eqref{eq:excess}.} We use:
\begin{itemize}
\item Lemma~\ref{lem:eig}(c), which gives $\delta\ge hD_R$ with $h=\tfrac12-\tfrac4n\ge0.49$;
\item $D_R\ge n\rho\ge n$;
\item $D_T\le\tau(2m-\tau)$, by Lemma~\ref{lem:count}(iii);
\item $U_0\ge2m$.
\end{itemize}
There are four regimes.
\begin{enumerate}
\item $\tau=0$. Then $D_T=0$, and $\codim\ge m\delta\ge3hD_R\ge1.47D_R$. So $E\ge0.47D_R\ge0.47n\rho$, and $0.47n\rho\ge 9\rho+6+n/40$ since $0.47n-9\ge 6+n/40$.
\item $1\le\tau\le(m-3)/2$. Then $m-2\tau\ge3$ and $\tau\le m/2$, so by Lemma~\ref{lem:fix} $\codim\ge\tau U_0+3\delta$. Hence
\[
E\ge\tau U_0+3hD_R-D_R-\tau(2m-\tau)=\tau(U_0-2m)+\tau^2+(3h-1)D_R\ge\tau^2+0.47n\rho .
\]
Since $\tau^2-9\tau\ge-21$ and $0.47n-9\ge 27+n/40$, this gives \eqref{eq:excess}.
\item $\tau\ge\max(1,(m-2)/2)$ and $m\le U_0/12$. Take the convex combination of the two bounds of Lemma~\ref{lem:fix}:
\[
\codim\ge0.8\,m\delta+0.2\,\tau U_0\ge1.176D_R+0.2\tau U_0 .
\]
Then $E\ge0.176D_R+\tau(0.2U_0-2m)\ge0.176n\rho+\tau U_0/30$, which exceeds $9\rho+9\tau+6+n/40$ because $0.176n\ge 70$ and $U_0/30\ge 2600$.
\item $\tau\ge(m-2)/2$ and $m>U_0/12$. Then $\tau>U_0/24-1\ge U_0/36=n(n-1)/72\ge5.5n$. Using $\codim\ge\tau U_0$ and $D_R\le n^2$,
\[
E\ge\tau(U_0-2m+\tau)-n^2\ge\tau^2-n^2 .
\]
We have $\tau^2/2\ge9\tau$, and for $n\ge400$, $\tau^2/2\ge\frac12\bigl(n(n-1)/72\bigr)^2\ge n^2+9n+6+n/40$. Since $\rho\le n$, \eqref{eq:excess} follows.
\end{enumerate}
For integers, $\tau>(m-3)/2$ implies $\tau\ge(m-2)/2$, so the four regimes cover all $\tau\ge0$.

\emph{Step 5: conclusion.} Steps 1--4 give $\Pr[\PsAut(A)\ne Z]\le q^{-n/40}+2q^{-n/40}$. Moreover $[\PsAut(A):Z]-1$ is the number of $g\notin Z$ fixing $A$, divided by $q-1$. So
\[
\mathbb E\bigl[[\PsAut(A):Z]-1\,\big|\,A\text{ inj.}\bigr]\le\frac{\sum_{g\notin Z}\Pr[gA=A,\ A\text{ inj.}]}{(q-1)\Pr[A\text{ inj.}]}\le\frac{2q^{-n/40}}{1-2q^{-U_0/2}}\le3q^{-n/40}.\qedhere
\]
\end{proof}

\section{Matrix spaces: full range, sharpness and enumeration}\label{sec:spaces}

\subsection{From tuples to spaces}
Let $A$ be injective with span $S\in\Gr(m,\Lambda(n,q))$. If $R\in\Aut(S)$, then $\Lambda^2R$ maps the basis $A_1,\dots,A_m$ of $S$ to another basis of $S$, so there is a unique $T\in\GL_m(q)$ with $(R,T)\in\PsAut(A)$; uniqueness uses injectivity. Conversely, the first component of every pseudo-automorphism lies in $\Aut(S)$. So $R\mapsto(R,T_R)$ is an isomorphism $\Aut(S)\to\PsAut(A)$ carrying $\F_q^\times I$ onto $Z$. A uniform injective $A$ has a uniformly distributed span, by $\GL_m(q)$-invariance.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
(i), case $3\le m\le N/2$. By the remarks above,
\[
\Pr[\Aut(S)\ne\F_q^\times I]=\Pr[\PsAut(A)\ne Z\mid A\text{ inj.}]\le\frac{2q^{-n/40}}{1-2q^{-N/2}}\le3q^{-n/40}.
\]

\emph{Duality.} Use the nondegenerate pairing $\langle X,Y\rangle=\sum_{i<j}X_{ij}Y_{ij}$ on $\Lambda(n,q)$, which is the canonical pairing between $\Lambda^2$ of a space and $\Lambda^2$ of its dual. The identity $\langle P^{\mathsf T}XP,Y\rangle=\langle X,PYP^{\mathsf T}\rangle$ holds over $\mathbb Z$, hence over every field, including characteristic two. Consequently $(P^{\mathsf T}SP)^\perp=P^{-1}S^\perp P^{-\mathsf T}$. Hence $S\mapsto S^\perp$ is a bijection $\Gr(m)\to\Gr(N-m)$ with $\Aut(S^\perp)=\{P^{-\mathsf T}:P\in\Aut(S)\}$, and it maps scalars to scalars. This gives (i) for $N/2\le m\le N-3$.

(ii) Let $m\in\{1,2\}$ and $n\ge3$. By orbit--stabiliser,
\[
|\Aut(S)|\ge\frac{|\GL_n(q)|}{|\Gr(m,\Lambda(n,q))|}\ge\frac{q^{n^2}/4}{4q^{m(N-m)}}\ge\frac{q^{n^2-2N+4}}{16}=\frac{q^{n+4}}{16},
\]
using $\gbinom Nm\le4q^{m(N-m)}$ and $m(N-m)\le 2N-4$. Duality transfers this to $m\in\{N-2,N-1\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
By Burnside's lemma,
\[
g(n,m)=\frac1{|\GL_n(q)|}\sum_{S}|\Aut(S)|=\frac{(q-1)\gbinom Nm}{|\GL_n(q)|}\Bigl(1+\mathbb E\bigl[[\Aut(S):\F_q^\times]-1\bigr]\Bigr).
\]
Here $(q-1)/|\GL_n(q)|=1/|\PGL_n(q)|$. For $3\le m\le N/2$, the expectation equals $\mathbb E[[\PsAut(A):Z]-1\mid A\text{ inj.}]$, which lies in $[0,3q^{-n/40}]$ by Theorem~\ref{thm:tuple}. Duality preserves $[\Aut(S):\F_q^\times]$, which extends this to $m\le N-3$. For $m\in\{1,2,N-2,N-1\}$, Theorem~\ref{thm:A}(ii) gives $\sum_S|\Aut(S)|\ge\gbinom Nm q^{n+4}/16$, hence $g(n,m)\ge\frac{q^{n+4}}{16(q-1)}\frac{\gbinom Nm}{|\PGL_n(q)|}$.
\end{proof}

\section{Groups of class two and exponent $p$}\label{sec:groups}

Let $p$ be odd. A group $G$ of class at most two and exponent $p$ with $G/G'\cong\F_p^n$ and $G'\cong\F_p^m$ has a commutator map $\beta:V\times V\to W$, with $V=G/G'$ and $W=G'$. It is alternating, bilinear and surjective. By Baer's correspondence \cite{Baer}, $G$ is recovered from $\beta$ as the set $V\times W$ with $(v,w)(v',w')=(v+v',w+w'+\tfrac12\beta(v,v'))$. Two such groups are isomorphic if and only if their commutator maps lie in one orbit of $\GL(V)\times\GL(W)$. A surjective $\beta$ corresponds to the subspace $S_\beta=\{\ell\circ\beta:\ell\in W^*\}$ of dimension $m$ in the space of alternating forms on $V$, which is $\Lambda(n,p)$ after a choice of basis. Two maps lie in one orbit if and only if the subspaces are congruent. Hence the isomorphism classes of these groups are in bijection with the $\GL_n(p)$-orbits on $\Gr(m,\Lambda(n,p))$, and $g(n,m)$ counts them.

\begin{lemma}\label{lem:autG}
For $G$ as above with subspace $S$, $|\Aut(G)|=p^{nm}\cdot|\Aut(S)|$.
\end{lemma}

\begin{proof}
Every automorphism of $G$ preserves $G'$ and induces $(R,T)\in\GL(V)\times\GL(W)$ with $T\beta(v,v')=\beta(Rv,Rv')$, that is, a pseudo-automorphism of $\beta$. Conversely, every such pair lifts to the automorphism $(v,w)\mapsto(Rv,Tw)$ of the Baer group, so the induced homomorphism $\Aut(G)\to\PsAut(\beta)$ is surjective. Its kernel consists of the automorphisms inducing the identity on $G/G'$ and on $G'$. These are $x\mapsto x\,\varphi(xG')$ with $\varphi\in\Hom(G/G',G')$: such a map is a homomorphism because $G'$ is central, and it is bijective because it is the identity modulo $G'$ and on $G'$. So the kernel has order $p^{nm}$. Finally $\PsAut(\beta)\cong\Aut(S_\beta)$, as in Section~\ref{sec:spaces}: since $\beta$ is surjective, $T$ is determined by $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
For a uniformly random $S$, Lemma~\ref{lem:autG} and Theorem~\ref{thm:A}(i) give $|\Aut(G)|=(p-1)p^{nm}$ with probability at least $1-3p^{-n/40}$.

For a uniformly random isomorphism class, let $\mathcal O$ be an orbit of $\PGL_n(p)$ on $\Gr(m,\Lambda(n,p))$ with nontrivial stabiliser $H$. Then
\[
\sum_{S\in\mathcal O}\bigl(|H_S|-1\bigr)=|\PGL_n(p)|\Bigl(1-\frac1{|H|}\Bigr)\ge\frac{|\PGL_n(p)|}2 .
\]
So the number of such orbits is at most
\[
\frac2{|\PGL_n(p)|}\sum_S\bigl([\Aut(S):\F_p^\times]-1\bigr)\le 2\eta\,\frac{\gbinom Nm}{|\PGL_n(p)|}\le 2\eta\,g(n,m),
\]
with $\eta\le3p^{-n/40}$ by Theorem~\ref{thm:B}. Hence a fraction $1-O(p^{-n/40})$ of the isomorphism classes have $\Aut(S)=\F_p^\times I$, and for these $|\Aut(G)|=(p-1)p^{nm}$.
\end{proof}

\begin{remark}
If $\Aut(S)=\F_p^\times I$, then the commutator map has no radical, so $Z(G)=G'$. Otherwise a radical vector $v$ would give the non-scalar automorphism $I+v\otimes f$ of $S$, for any $f\in V^*$ with $f(v)=0$. So almost every such group also satisfies $Z(G)=G'=\Phi(G)$, in the full range $3\le m\le N-3$.
\end{remark}

\section{Remarks and open problems}\label{sec:open}

\begin{remark}[Constants]
We have not tried to optimise $n\ge400$ or the exponent $n/40$. The proof shows that, for fixed $m\ge3$, the failure probability is at most $q^{-cn}$ for a constant $c>0$. For $m=\Theta(n)$, \cite{BLQR} obtain the much better error $q^{-\Omega(n^2)}$, so the two results are complementary: theirs is sharper in the linear range, ours covers all $m$.
\end{remark}

\begin{question}[Error term]
For fixed $m\ge3$, is $\Pr[\Aut(S)\ne\F_q^\times I]=q^{-(m-2)(n-1)+O(1)}$? The candidate extremal event is that $S$ is fixed by some $R=\mathrm{diag}(a,\dots,a,b)$, which by the remark after Lemma~\ref{lem:eig} has probability about $q^{2n}q^{-m(n-1)}$.
\end{question}

\begin{question}[Small $n$]
A dimension count suggests rigidity with probability bounded away from zero for $m=3$ as soon as $\dim\GL_n-1<3\binom n2$, that is, $n\ge 6$. Determine the exact set of $(n,m,q)$ for which random spaces are rigid with positive probability, or with probability tending to one as $q\to\infty$.
\end{question}

\begin{question}[Symmetric and general bilinear maps]
The method should give the full-range analogue for $S^2V\otimes W$ (cube-zero commutative algebras) and for $V\otimes V\otimes W$, with Lemma~\ref{lem:unip} replaced by its symmetric or tensor counterpart. For general bilinear maps under $\GL(V)$ acting diagonally, one expects the threshold $m=2$.
\end{question}

\begin{question}[Average-case isomorphism]
Rigidity is the first step of average-case isomorphism algorithms for alternating matrix spaces \cite{LiQiao,BLQW}. Does Theorem~\ref{thm:A} extend the range of their $q^{O(n)}$ average-case algorithm from $m=\Theta(n)$ to all $3\le m\le N-3$?
\end{question}


\begin{thebibliography}{99}

\bibitem{Baer}
R.~Baer, \emph{Groups with abelian central quotient group}, Trans. Amer. Math. Soc. \textbf{44} (1938), 357--386.

\bibitem{BNV}
S.~R.~Blackburn, P.~M.~Neumann and G.~Venkataraman, \emph{Enumeration of Finite Groups}, Cambridge Tracts in Mathematics, Cambridge University Press, 2007.

\bibitem{BLQR}
M.~Bl\"aser, Y.~Li, Y.~Qiao and A.~Rogovskyy, \emph{On average orders of automorphism groups of bilinear maps over finite fields}, arXiv:2503.07299, 2025.

\bibitem{BLQW}
P.~A.~Brooksbank, Y.~Li, Y.~Qiao and J.~B.~Wilson, \emph{Improved algorithms for alternating matrix space isometry: from theory to practice}, in: 28th Annual European Symposium on Algorithms (ESA 2020), LIPIcs \textbf{173} (2020), 26:1--26:15.

\bibitem{ErdosRenyi}
P.~Erd\H{o}s and A.~R\'enyi, \emph{Asymmetric graphs}, Acta Math. Acad. Sci. Hungar. \textbf{14} (1963), 295--315.

\bibitem{Higman}
G.~Higman, \emph{Enumerating $p$-groups. I. Inequalities}, Proc. London Math. Soc. (3) \textbf{10} (1960), 24--30.

\bibitem{LiQiao}
Y.~Li and Y.~Qiao, \emph{Linear algebraic analogues of the graph isomorphism problem and the Erd\H{o}s--R\'enyi model}, in: 58th IEEE Annual Symposium on Foundations of Computer Science (FOCS 2017), 463--474; arXiv:1708.04501.

\bibitem{LiQiao26}
Y.~Li and Y.~Qiao, \emph{From almost tight $p$-group enumeration to 2-group domination among finite groups}, arXiv:2610.14509, 2026.

\bibitem{Macdonald}
I.~G.~Macdonald, \emph{Symmetric Functions and Hall Polynomials}, 2nd ed., Oxford University Press, 1995.

\bibitem{Sims}
C.~C.~Sims, \emph{Enumerating $p$-groups}, Proc. London Math. Soc. (3) \textbf{15} (1965), 151--166.

\bibitem{Wright}
E.~M.~Wright, \emph{Graphs on unlabelled nodes with a given number of edges}, Acta Math. \textbf{126} (1971), 1--9.

\end{thebibliography}
\end{document}